\documentclass[11pt]{article}
\usepackage{placeins}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{csquotes}
\usepackage[doi=false,isbn=false,url=false,eprint=false,maxbibnames=99,date=year,backend=bibtex]{biblatex}
\renewbibmacro{in:}{}
\AtEveryBibitem{\clearlist{language}}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=black,filecolor=black,urlcolor=black,citecolor=black}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[thm]{Remark}

\numberwithin{equation}{section}
\newcommand*{\eps}{\varepsilon}
\newcommand*{\RR}{\mathbb{R}}
\newcommand*{\NN}{\mathbb{N}}
\newcommand*{\ZZ}{\mathbb{Z}}
\newcommand*{\EE}{\mathbb{E}}      
\newcommand*{\PP}{\mathbb{P}}      
\newcommand*{\bP}{\mathbf{P}}      
\newcommand*{\bE}{\mathbf{E}}      

\newcommand*{\cF}{\mathcal{F}}
\newcommand*{\cG}{\mathcal{G}}

\newcommand*{\cT}{\mathcal{T}}     
\newcommand*{\dT}{\partial\mathcal{T}} 
\newcommand*{\dimH}{\dim_{\mathrm H}}

\newcommand*{\cN}{\mathcal{N}}     
\newcommand*{\cR}{\mathcal{R}}

\newcommand*{\qmin}{q_{\min}}      
\newcommand*{\qmax}{q_{\max}}      
\newcommand*{\bmin}{\beta_{\min}}  
\newcommand*{\bmax}{\beta_{\max}}  

\hypersetup{pdftitle={Branching random walks in random environment: speed spectrum and the history of leaders}}
\title{Branching random walks in random environment:\\speed spectrum and the history of leaders}
\author{David Geldbach\\ \small\texttt{david.geldbach@gmail.com}}
\date{9 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Trace a particle at the front of a branching random walk in a random environment back to the
origin: what environment did its ancestors see? We study this question on $\ZZ^d$ in a stationary ergodic environment with branching rates bounded above and away from zero. We do this by counting particles whose rescaled displacement is near a vector $v$ and along whose ancestral path the time average of an observable of the environment is near $y$. For each fixed $(v,y)$, the set of lines of descent with limiting velocity $v$ and history $y$ almost surely has Hausdorff dimension $y_1-I(v,y)$ with respect to the genealogical tree when this quantity is positive, and is empty when it is negative. Here $y_1$ is the average branching rate and $I$
is the quenched rate function of a single walker for the pair. From this speed spectrum we can then read off the limiting shape of the process and, when the extremal velocity--history pair in a given direction is unique, the limiting history of particles that are extremal in that direction. 

For the special case of the simple random walk on $\mathbb{Z}$ with i.i.d.\ two-valued branching rates, we compute these limits and characterise the optimal ancestral paths in the associated first-moment variational problem.
\end{abstract}


\medskip
\noindent\textbf{AI provenance statement.} This draft was developed with the extensive help of AI systems. The text and the proofs are written primarily by AI; the question, the choice of models and the conceptualisation of the results are the author's. The proofs use methods familiar to the author and draw on the author's previous work. They have not yet been fully checked. The AI models used were Claude Fable 5.2, Claude Opus 5.5 and ChatGPT Astra 6.2. A more polished and checked version will be published to arXiv in the future.

\section{Introduction}\label{sec:intro}

\subsection{The model}
Start with one particle at the origin of $\ZZ^d$. Given the environment $\omega$, particles
move and reproduce independently. The jump rates $q$, the branching rate $b$ and the
observable $\phi$ are measurable functions of the environment (for each step in the case of $q$).

Throughout the paper we make the following standing assumptions.
\begin{enumerate}[label=\textup{(A\arabic*)},nosep]
\item The environment is stationary and ergodic under the lattice shifts $(T_x)_{x\in\ZZ^d}$.
\item A particle at $x$ jumps to $x+e$ at rate $q(T_x\omega,e)\in[\qmin,\qmax]$ for each
nearest-neighbour step $e$, where $0<\qmin\le\qmax<\infty$.
\item It splits into two at rate $\beta(x)=b(T_x\omega)\in[\bmin,\bmax]$, where
$0<\bmin\le\bmax<\infty$. There are no deaths.
\item The observable $h(x)=\phi(T_x\omega)\in\RR^k$ is bounded, with $h_1=\beta$.
\end{enumerate}
Write $\bP$, $P_x^\omega$ and $\PP_x^\omega$ for the environment law and the quenched laws of one walker $X$
and of the branching process started at $x$, respectively. Their expectations are $\bE$, $E_x^\omega$ and $\EE_x^\omega$.
An omitted starting site is the origin. For one walker put $\Xi_t=(X_t-X_0,\int_0^t h(X_r)\,dr)$.
For a particle $u$ in the population $N_t$ at time $t$, write $X_u(r)$ for its ancestral position at $r\le t$
and $\Sigma_t(u)$ for $\Xi_t/t$ along that path. Write $\cT$ for the genealogical tree and $\dT$ for its set of rays.
Two rays that split at time $r$ are at distance $e^{-r}$. A ray $\gamma$ is an infinite line of descent, with member $\gamma_t$ at time $t$.
Let $E(v,y)$ be the set of rays for which $\Sigma_t(\gamma_t)\to(v,y)$. We call $v$ the velocity and $y$ the history.

\subsection{Results}

Under (A1)--(A4), $\Xi_t/t$ for the walk from the origin has a deterministic
good convex large deviation rate $I$ for almost every environment (Proposition~\ref{prop:origin}).
For a small ball $B$ about $(v,y)$, the many-to-one formula gives the first moment
\begin{equation}\label{eq:heuristic}
 \EE^\omega\#\{u\in N_t:\Sigma_t(u)\in B\}
 =E_0^\omega\!\left[e^{\int_0^t\beta(X_r)\,dr}\,\mathbf1_{\{\Xi_t/t\in B\}}\right]
 \ \approx\ e^{t(y_1-I(v,y))}.
\end{equation}
On the exponential scale, as $t\to\infty$ and then $B$ shrinks to $(v,y)$, branching contributes
$y_1$ per unit time and the walk pays $I(v,y)$. The rays through each particle at time $t$ form a
set of diameter at most $e^{-t}$. This suggests the speed spectrum and its feasible set
\begin{equation}\label{eq:L}
 L(v,y)=y_1-I(v,y),\qquad K=\{(v,y):L(v,y)\ge0\}.
\end{equation}

\begin{thm}[Speed spectrum]\label{thm:spectrum}
For $\bP$-almost every environment and each fixed
$(v,y)\in\RR^d\times\RR^k$: if $L(v,y)<0$, then $E(v,y)$ is almost surely empty;
if $L(v,y)>0$, then almost surely $E(v,y)\ne\emptyset$ and $\dimH E(v,y)=L(v,y)$.
\end{thm}

\begin{remark}\label{rem:all}
We state the following extensions without proof. If (A3) allows $\bmin=0$, let
$G=\{\limsup_{n\to\infty}n^{-1}\log\#N_n>0\}$. For almost every environment the positive-level conclusion of
Theorem~\ref{thm:spectrum} holds almost surely on $G$, and the negative-level conclusion holds almost surely.
The quenched probability of $G$ is positive when $\{L>0\}\ne\emptyset$ and is one for i.i.d.\ branching rates
independent of the jump rates with $\bP(b>0)>0$. In $d\ge3$ it can lie strictly between zero and one, in a branching
construction using the single-walk environment of \cite[Theorem~3]{bramson_shortest_2006}.
Almost surely on $G$, simultaneously for all nonempty compact connected $C\subseteq K$, the rays for which the set of
limit points of $\Sigma_t$ is exactly $C$ form a nonempty set of dimension $\inf_{z\in C}L(z)$; this includes
singletons with $L=0$. Under the standing assumption $\bmin>0$, $G$ has probability one.
\end{remark}

We next describe the whole particle cloud and the ancestral histories of its leaders in a given direction.

\begin{cor}[Limit shape]\label{cor:shape}
For almost every environment, almost surely the cloud
$\{X_u(t)/t:u\in N_t\}$ converges in Hausdorff distance to the compact convex set $\mathcal V$,
the projection of $K$ to the velocity coordinate. In every direction $\theta\ne0$,
$\max_{u\in N_t}\theta\cdot X_u(t)/t\to m_\theta:=\max_{v\in\mathcal V}\theta\cdot v$.
\end{cor}

\begin{cor}[History of the leaders]\label{cor:leaders}
Fix $\theta\in\RR^d\setminus\{0\}$ and suppose that exactly one
point $(v_\theta,y_\theta)$ of $K$ maximises $\theta\cdot v$. Then for almost every environment,
almost surely, for every choice of particles $u_t\in N_t$ maximising $\theta\cdot X_u(t)$,
\[
 \frac{X_{u_t}(t)}{t}\to v_\theta,\qquad
 \frac1t\int_0^t h(X_{u_t}(r))\,dr\to y_\theta \qquad(t\to\infty).
\]
\end{cor}
Under this uniqueness hypothesis we call $y_\theta$ the history of the leaders.

\subsection{A Bernoulli environment on the line}\label{subsec:bernoulli}

We now turn to a special choice of environment and walk to illustrate the results of the previous subsection.
Let the walk jump to each neighbour on $\ZZ$ at rate $q>0$ and take $h=\beta$. Independently at
each site $i$, the branching rate $\beta_i$ is $b_+$ with probability $p\in(0,1)$ and $b_-$
otherwise, where $0<b_-<b_+$. Call the sites of rate $b_+$ fertile. For $a\ge0$ and $s\in\RR$,
put $m(s)=\max(sb_-,sb_+)$ and let $(R_i(a,s))_{i\in\ZZ}$ be the unique $[0,1]$-valued solution of
\begin{equation}\label{eq:R}
 R_i(a,s)=\frac{1}{2+(a+m(s)-s\beta_i)/q-R_{i-1}(a,s)}.
\end{equation}
The mean logarithmic cost of crossing one site is
\begin{equation}\label{eq:A}
 A(a,s)=-\bE\log R_0(a,s).
\end{equation}
For $s>0$ write $A_a$ and $A_s$ for its partial derivatives, with the right derivative in $a$ at $a=0$, and put $v_c=1/A_a(0,1)$.

\begin{thm}[Bernoulli branching rates]\label{thm:example}
For almost every environment, almost surely,
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\max_{u\in N_t}X_u(t)/t\to v_*$ and $\min_{u\in N_t}X_u(t)/t\to-v_*$, where $v_*=\min_{a\ge0}(b_++a)/A(a,1)$;
\item for every choice of rightmost or leftmost particles, the fraction of ancestral time spent on fertile sites converges to
$\varphi_*=(y_*-b_-)/(b_+-b_-)$, where $y_*=b_+-v_*A_s(a_*,1)$ and $a_*$ is the unique minimiser in (a); moreover $\varphi_*>p$;
\item $v_*\le v_c$ if and only if $b_+A_a(0,1)\le A(0,1)$. In this case $v_*=b_+/A(0,1)$ and
\[
 \varphi_*=\Bigl(1-\frac{v_*}{v_c}\Bigr)+\frac{v_*}{v_c}\,\varphi_c,
 \qquad \varphi_c=1-\frac{A_s(0,1)}{(b_+-b_-)A_a(0,1)}.
\]
\end{enumerate}
\end{thm}

\begin{figure}[p]
\centering
\includegraphics[width=0.8\textwidth]{figs/zd_scenery_spectrum_v2.pdf}
\caption{The nonnegative part of the speed spectrum $L(v,y)$ for the model of Section~\ref{subsec:bernoulli} with $q=1/2$, $p=1/4$, $b_-=1$, $b_+=3$.
The ridge is the maximising history $y^*(v)$, with open circles at $|v|=v_c$ and dots at the fronts. The dashed segment is $L(0,y)=y$; the square marks the typical walker and the triangle the maximum.}\label{fig:spectrum}

\bigskip
\includegraphics{figs/zd_paths_combined.pdf}
\caption{$q=1/2$, $b_-=1$, $p=0.02$. Top: $b_+=1.5$ ($v_*>v_c$); bottom: $b_+=10$ ($v_*<v_c$).
(a)~Eight walk bridges per row, weighted by $e^{\int_0^{50}\beta(X_r)dr}$, from $0$ to the rightmost site with expected count at least one at time $50$; site $33$ is the only fertile site shown.
(b) Optimal rescaled paths of Proposition~\ref{prop:paths}; shading shows the positions attained by some optimiser.}\label{fig:leaders}
\end{figure}
Part (c) expresses the limiting fertile-time fraction as a mixture of $1$ and $\varphi_c$, the fertile-time fraction at speed $v_c$.
The variational problem below explains how a path with a stationary phase and a phase of speed $v_c$ can give this mixture.
The theorem determines the total fertile-time fraction; the time profile of an actual leader is a separate question.

The following variational problem shows why the two regimes differ. Rescale a line of descent up to time $t$ to a path
$x\colon[0,1]\to\RR$, $x(r)\approx X_u(rt)/t$, with history $y(r)\in[b_-,b_+]$, the local average of $\beta$ along it. By
\eqref{eq:L}, the expected number of particles whose ancestry follows $(x,y)$ up to time $rt$ is heuristically $e^{tB(r)+o(t)}$, where
\[
 B(r)=\int_0^r L\bigl(\dot x(\rho),y(\rho)\bigr)\,d\rho .
\]
If $B(r)<0$ for some $r$, the heuristic predicts an exponentially small probability that any particle follows the path up to time $rt$.

\begin{prop}[Optimal ancestral paths]\label{prop:paths}
Let $\mathcal P$ be the set of pairs $(x,y)$, where $x\colon[0,1]\to\RR$ is absolutely continuous with $x(0)=0$ and
$x(1)=v_*$, and $y\colon[0,1]\to[b_-,b_+]$ is measurable, such that $B(r)\ge0$ for all $r\in[0,1]$.
Then $\max_{\mathcal P}B(1)=0$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $v_*\ge v_c$, the maximisers are the straight path $x(r)=v_*r$ with history $y=y_*$ almost everywhere.
\item If $v_*<v_c$, a pair $(x,y)\in\mathcal P$ is a maximiser if and only if $0\le\dot x\le v_c$ almost everywhere,
$x(r)\le v_*r$ for all $r$, and $y=b_+-A_s(0,1)\,\dot x$ almost everywhere.
\end{enumerate}
\end{prop}

\FloatBarrier
In case (b) the straight path is still a maximiser. So is the path with $(\dot x,y)=(0,b_+)$ for a fraction $1-v_*/v_c$ of the time and
$\dot x=v_c$ thereafter, and so is any alternation of waiting and running that stays below the
line $r\mapsto v_*r$ (Figure~\ref{fig:leaders}(b)). Which of these optimal paths the actual leaders follow is not determined by
first moments; Figure~\ref{fig:leaders}(a) shows independent bridges under the first-moment law for comparison.
For $q=1/2$, $p=1/4$, $b_-=1$ and $b_+=3$, the front speed is $v_*\approx2.0552>v_c$ and the
fraction of ancestral time on fertile sites is $\varphi_*\approx49.4\%$ (from the front history marked in Figure~\ref{fig:spectrum}).

\subsection{Related work}
For homogeneous branching random walks, Biggins \cite{biggins_shape_1978,biggins_shape_corrigendum_2026} proved the shape theorem,
and Attia and Barral computed simultaneous dimension spectra
\cite{attia_hausdorff_2014,attia_erratum_2017}. For discrete-time branching random walks in spatial random environments, Comets and Popov
\cite{comets_shape_2007} described the shape of the set of sites occupied at a given time and established local population growth rates. In discrete-time models with two possible site means, Greven and den Hollander
\cite{greven_branching_1992} described by a variational formula how the environment selects ancestral paths, and found a
transition from zero to positive effective drift. In such a model with only rightward steps and holding, Baillon, Cl\'ement,
Greven and den Hollander \cite[Theorem~3(iii)]{baillon_variational_1993} showed that a typical particle conditioned on an
ancestral speed $\theta$ below a critical speed $\theta_c$ spends at least a fraction $1-\theta/\theta_c$ of its ancestral time on a
vanishing fraction of the sites it visits; Theorem~\ref{thm:example}(c) gives the leaders' fertile-time fraction across the threshold. The first moment $U(t,x)=\EE^\omega\#\{u\in N_t:X_u(t)=x\}$ solves the parabolic Anderson model
$\partial_tU=\mathcal L^{*}U+\beta U$ with potential $\beta$, where $\mathcal L^{*}$ is the adjoint of the generator of the walk \cite{gartner_parabolic_1990,konig_parabolic_2016};
the speed spectrum $L$ and the wait-then-run optimiser in Proposition~\ref{prop:paths}(b) have this first-moment interpretation.
For the one-dimensional parabolic Anderson model with drift, Drewitz \cite{drewitz_lyapunov_2008} represented the Lyapunov
exponent through hitting times and found a transition from zero to positive speed of the walk under the Feynman--Kac measure;
in the continuum, Drewitz and Schmitz \cite{drewitz_invariance_2022} found the same split into a linear and a strictly concave branch
and constructed random potentials whose front speed lies strictly below the critical speed.
On $\ZZ$ with bounded positive i.i.d.\ branching rates, \v{C}ern\'y and Drewitz \cite{cerny_quenched_2020} identified the linear branch of the
quenched first-moment exponent and its zero at the front speed, which is $v_*$ of Theorem~\ref{thm:example}(a). Under their condition
$v_*>v_c$ they proved a functional central limit theorem for the maximum on the scale $\sqrt t$ under the joint law;
their result does not cover the regime $v_*\le v_c$. In the regime $v_*>v_c$ Kriechbaum \cite{kriechbaum_tightness_2026} proved
annealed tightness about an environment-dependent centre, and in both regimes \v{C}ern\'y and Dalessi \cite{cerny_tightness_2026}
proved quenched tightness about the quenched median.
For branching Brownian motion with breeding potential $\beta|x|^p$, Berestycki, Brunet, Harris, Harris and Roberts
\cite{berestycki_growth_2015} described the almost-sure population growth rates by a variational problem over rescaled paths,
in which the accumulated growth along the path must stay nonnegative at every intermediate time; Proposition~\ref{prop:paths} is a problem of the same kind.
Berestycki, Gantert, Geldbach and Shi posed the ancestral environment question on Galton--Watson trees
\cite[\S2.9, question~(iv)]{berestycki_biased_2025}. For speed spectra in the hyperbolic plane and on
hyperbolic groups, see \cite{geldbach_hyperbolic_2026,geldbach_branching_2026}.

\subsection{Organisation of the paper}
Section~\ref{sec:prelim} obtains the large deviation principle at the origin from the discrete-time
theorem of Rassoul-Agha and Sepp\"al\"ainen \cite[Theorem~2.1]{rassoul-agha_process-level_2011}; for the velocity alone,
the quenched principle in ergodic environments goes back to Varadhan \cite{varadhan_large_2003}.
In Section~\ref{sec:uniform}, ergodicity places a site with these bounds close to each starting
point in a ball of radius $Ct$, and ellipticity bounds the cost of reaching it.
In Section~\ref{sec:bounds}, the first moment gives the upper bound. A second-moment estimate
on successive time blocks gives a measure of the required dimension. Section~\ref{sec:leaders}
proves the shape theorem and localises particles near a directional front to the corresponding face of $K$.
Section~\ref{sec:example} computes the Bernoulli speed spectrum and the leaders' fertile-time fraction, and proves Proposition~\ref{prop:paths}.

\section{Preliminaries}\label{sec:prelim}

\subsection{The genealogical tree}

Condition on the environment. Children evolve independently, and at a split time $N_t$ contains the two children in place of their parent.
By (A3) the population dominates a Yule process of rate $\bmin$ and is dominated by
one of rate $\bmax$. Thus only finitely many particles are born in bounded time. On any ancestral path write
\[
 \Xi_{[a,b]}=\left(X_u(b)-X_u(a),\int_a^b h(X_u(r))\,dr\right),
 \qquad \Xi_t=\Xi_{[0,t]},\qquad \Sigma_t=\Xi_t/t\quad(t>0).
\]
We use the same notation for a single walk. Write $A_t$ for the history coordinate
of $\Sigma_t$. By (A4), $tA_{t,1}$ is the integrated branching rate, and
$\Xi_{[a,b]}$ is additive over adjacent intervals.

We suppress $\omega$ in quenched laws and expectations. Unsubscripted $P,E$ denote probability and expectation for the auxiliary randomisation in the construction at hand.

A \emph{ray} $\gamma=(\gamma_t)_{t\ge0}$ is a line of descent, with $\gamma_t\in N_t$
and $\gamma_r$ its ancestor at each $r\le t$. Its level set is
$E(v,y)=\{\gamma\in\dT:\Sigma_t(\gamma_t)\to(v,y)\}$, where the limit runs over real
times; we abbreviate $\Sigma_t(\gamma_t)$ to $\Sigma_t(\gamma)$. Give $\dT$ the metric $d(\gamma,\gamma')=e^{-\tau(\gamma,\gamma')}$,
where $\tau$ is the first time the labels differ and $\tau(\gamma,\gamma)=\infty$.
Agreement up to a given time is transitive, so $d$ is an ultrametric. For $u\in N_t$
the cylinder $[u]=\{\gamma:\gamma_t=u\}$ is nonempty (follow the first child at each
split). For any $\gamma\in[u]$ it is exactly the open ball $B(\gamma,e^{-t})$, since
agreement at $t$ means $\tau>t$. Thus the cylinders at $t$ cover $\dT$ by sets of
diameter at most $e^{-t}$. The boundary is compact. From any sequence of rays,
diagonal extraction in the finite sets $N_n$, $n\in\NN$, gives a subsequence whose
labels eventually agree at each integer time. Those labels and their ancestors
define the limiting ray. We take $\dimH\emptyset=-\infty$.

\subsection{Moment and dimension bounds}

For a path $w$ put
$B_{a,b}(w)=\int_a^b\beta(w_r)\,dr$. Under $E_x^{(s)}$, two walks $X^1,X^2$ follow
one walk $X$ from $x$ up to $s$, then continue independently from $X_s$.
The ordered-pair identity is the binary, distinct-particle case of the many-to-few
lemma of Harris and Roberts \cite[Lemma~1]{harris_many--few_2017}.

\begin{lem}[Many-to-one and many-to-two]\label{lem:m21}
For nonnegative measurable functions $f$ of one path and $g$ of two paths up to $t$,
\begin{align*}
 \EE_x\sum_{u\in N_t} f(X_u)
 &=E_x\big[e^{B_{0,t}(X)}f(X)\big],\\
 \EE_x\sum_{\substack{u,w\in N_t\\u\ne w}}g(X_u,X_w)
 &=2\int_0^t E_x^{(s)}\!\left[\beta(X_s)
 e^{B_{0,s}(X)+B_{s,t}(X^1)+B_{s,t}(X^2)}g(X^1,X^2)\right]ds .
\end{align*}
\end{lem}

\begin{proof}
Follow a fair choice of child at each split. Given the tree this selects $u$ at time
$t$ with probability $2^{-j}$ if its line has split $j$ times. By the strong Markov
property one can run a single walk along the chosen line and mark it with an
independent unit Poisson clock run at time $B_{0,t}(X)$. Conditional on the walk,
the split count thus satisfies $E[2^j\mid X]=e^{B_{0,t}(X)}$, proving the first identity.
For the second, count each ordered pair at its separating split. There are two orders
for the child subtrees. Conditional on the common path, many-to-one in each subtree
gives the two independent continuations and their weights. Integrate against the
split intensity $\beta(X_u(s))\,ds$ of each living particle and apply the first
identity at $s$ to the common path.
\end{proof}

\begin{lem}[Mass distribution principle]\label{lem:mdp}
Let $\mu$ be a finite Borel measure on $\dT$ and $A$ a Borel set of positive
$\mu$-mass. If $\liminf_{r\downarrow0}\log\mu(\bar B(\gamma,r))/\log r\ge D>0$
for $\mu$-almost every $\gamma\in A$, then $\dimH A\ge D$.
\end{lem}

\begin{proof}
For $0<a<D$ some positive-mass subset of $A$ satisfies $\mu(\bar B(\gamma,r))\le r^a$
for all $r<1/n$ with a common $n$ (test rational radii). Restricting $\mu$ to this subset,
Falconer's mass distribution principle gives $\dimH A\ge a$ \cite[Principle~4.2]{falconer_fractal_2003}.
Let $a\uparrow D$.
\end{proof}

\subsection{Large deviations at the origin}

\begin{prop}[Quenched principle at the origin]\label{prop:origin}
Under (A1)--(A4) there is a deterministic good convex rate function
$I:\RR^{d+k}\to[0,\infty]$ such that, for $\bP$-almost every $\omega$, all open
$O$ and all closed $F$ satisfy
\[
 \liminf_{t\to\infty}t^{-1}\log P_0^\omega(\Xi_t/t\in O)\ge-\inf_O I,
 \qquad
 \limsup_{t\to\infty}t^{-1}\log P_0^\omega(\Xi_t/t\in F)\le-\inf_F I .
\]
\end{prop}

\begin{proof}
\emph{Lazy chains.} By (A2), $Q=2d\qmax$ bounds the total jump rate.
By (A4), $H=\max(1,\|h\|_\infty)$ is finite, using the Euclidean norm for $h$.
For each integer $m>2Q$, take the chain $Y$ from $0$ with step set
$\cR=\{0,\pm e_1,\ldots,\pm e_d\}$. At $x$ its nonzero step probabilities
are $p_x(e)=q(T_x\omega,e)/m$ and $p_x(0)=1-\sum_{e\ne0}p_x(e)$.
All are at least $a_m=\min(\qmin/m,1/2)$ by (A2). Recode the environment as
$(p_x,h(x))_{x\in\ZZ^d}$ in the compact metric space
\[
 \big(D_m\times[-H,H]^k\big)^{\ZZ^d},
 \qquad D_m=\{p\in[a_m,1]^{\cR}:\textstyle\sum_{e\in\cR}p(e)=1\}.
\]
The coding commutes with shifts, so (A1) gives a stationary ergodic image law.
Shifts are homeomorphisms. The kernel and observable at the origin are continuous
coordinate projections and the path statistics have the original quenched law.
Every lattice point is a sum of allowed steps and $|\log p_x(e)|$ is bounded.
Thus Rassoul-Agha and Sepp\"al\"ainen's process-level principle applies
\cite[Theorem~2.1]{rassoul-agha_process-level_2011}. Integrating the first future
step and the observable at the origin against the empirical process measure is
continuous and affine. Its image is $(Y_n/n,n^{-1}\sum_{j=0}^{n-1}h(Y_j))$,
so contraction gives a deterministic good convex rate $J_m$
\cite[Theorem~4.2.1]{dembo_large_1998}. Intersect the full-measure sets over $m$.
With $n=\lfloor mt\rfloor$, $h_j=h(Y_j)$, the variables
\[
 Z_t^m=\left(\frac{Y_n}{t},\frac1{mt}\sum_{j=0}^{n-1}h_j\right)
 \quad\text{have rate}\quad K_m(v,y)=mJ_m(v/m,y)\quad\text{at speed }t .
\]
Indeed $n/t\to m$, and replacing $n/t$ by $m$ in the rescaled averages costs
$O_m(t^{-1})$ since steps and observables are bounded.

\emph{The clock error.} Take i.i.d.\ unit exponentials $U_i$ independent of $Y$
and put $S_j=m^{-1}\sum_{i=1}^j U_i$, $S_0=0$. Uniformisation
gives $X_r=Y_j$ on $[S_j,S_{j+1})$. At $S_n$ the displacement is $Y_n$ and the
integral is $m^{-1}\sum_{j<n}h_j U_{j+1}$, so
\[
 |\Xi_t-tZ_t^m|\le |X_t-X_{S_n}|+H|S_n-t|
        +m^{-1}\Big|\sum_{j<n}h_j(U_{j+1}-1)\Big|.
\]
Fix $0<\rho\le1$ and put $\delta=m^{-1/3}$. The exponential Chernoff bound gives
$P(|S_n-t|>\delta t)\le2e^{-cmt\delta^2}$ for large $m,t$, since
$|n/m-t|\le1/m$. On the complementary event the middle term is at most $H\delta t$.
The first term is at most the number of actual jumps in $[(1-\delta)t,(1+\delta)t]$.
By uniformisation at rate $Q$ this count is dominated by $\mathrm{Poisson}(2Q\delta t)$,
whose tail at $\rho t$ is at most $(2eQ\delta/\rho)^{\rho t}$ for large $m$.
For each coordinate $i$, put $b_j=(h_j)_i$. For $|\lambda|H\le1/2$,
$\log E[e^{\lambda b_j(U_{j+1}-1)}\mid Y]\le\lambda^2 H^2$.
Applying Chernoff with $\lambda=\pm\rho/(2\sqrt{k}H^2)$ and summing over coordinates
bounds the probability that the last term exceeds $\rho t$ by
$2k\exp[-mt\rho^2/(4kH^2)]$. Since $m\delta^2\to\infty$ and $\delta\to0$, the
coupling laws $P^{\omega,m}$ satisfy, for every $\eta>0$ (take $3\rho<\eta$),
\[
 \lim_{m\to\infty}\limsup_{t\to\infty}t^{-1}\log
 \sup_\omega P^{\omega,m}(|\Xi_t/t-Z_t^m|\ge\eta)=-\infty .
\]

\emph{Passage to the limit.} The exponentially good approximation theorem
\cite[Theorem~4.2.16(a)]{dembo_large_1998} now gives a weak principle with rate
\[
 I(z)=\sup_{r>0}\liminf_{m\to\infty}\inf_{B(z,r)}K_m .
\]
The history is bounded, and the Poisson upper-tail bound for $|X_t|$ gives exponential tightness, hence the full principle and
goodness of $I$ \cite[Lemma~1.2.18]{dembo_large_1998}.
The displayed formula holds on every subsequence of $m$ with the same $I$, by
uniqueness of the rate. Hence $\limsup_m\inf_{B(z,r)}K_m\le I(z)$ for every $r>0$.
For fixed $r$ the function $z\mapsto\inf_{B(z,r)}K_m$ is convex by convexity of $K_m$
and of the ball. Apply its convexity inequality at two finite-rate points, take the
lower limit on the left and the upper limits on the right, then take the supremum
over $r$. This proves convexity of $I$.
\end{proof}

\section{From the origin to every starting point}\label{sec:uniform}

A site $g$ is good for an event $G$ if the shifted environment $T_g\omega$
belongs to $G$. We shall take $G$ to be the event that a given deviation bound
holds at the origin from some fixed time onwards.

\begin{lem}[A good point in every ball]\label{lem:ergodic}
Assume (A1) and let $\mathscr G$
be a countable family of measurable environment events. Almost surely, for every $C>0$,
$0<\eps\le1$ and every $G\in\mathscr G$ with
\[
   \bP(G^c)<\tfrac12\rho, \qquad
   \rho=\left(\frac{\eps}{2(\sqrt d\,C+\eps)}\right)^d,
\]
for all sufficiently large $t$, every ball $\bar B(x,\eps t)$ centred at
a lattice site $|x|\le Ct$ contains a good point.
\end{lem}

\begin{proof}
Write $Q_n=[-n,n]^d\cap\ZZ^d$. By the pointwise ergodic theorem
\cite[Theorem~1.2]{lindenstrauss_pointwise_2001}, the fraction of bad sites
in $Q_n$ tends to $\bP(G^c)$, since these cubes form a tempered F\o lner
sequence and the shifts are ergodic. This holds on one event for all
$G\in\mathscr G$. Put $m=\lfloor\eps t/\sqrt d\rfloor$ and
$n=\lfloor Ct\rfloor+m$. The cube $x+\{0,\ldots,m\}^d$ lies in both
$\bar B(x,\eps t)$ and $Q_n$. Polynomial growth of $\ZZ^d$ gives the
positive limiting volume fraction $(m+1)^d/|Q_n|\to\rho$.
Eventually there are fewer than $(m+1)^d$ bad sites in all of $Q_n$.
\end{proof}

\emph{Bridges.} Put $Q=2d\qmax$. By (A4), $H=\sup_x|h(x)|$ is finite.
If $m=|u-w|_1\le s$ and $s>0$, (A2) gives
\begin{equation}\label{s3:eq:bridge}
   P_u^\omega(X_s=w)\ge e^{-Qs}\qmin^m\frac{s^m}{m!}\ge e^{-Ds},
   \qquad D=Q+\log^+(1/\qmin).
\end{equation}
Indeed, prescribe a shortest path and integrate over its $m$ ordered jump
times in $[0,s]$, with no further jump before $s$. The jump rates contribute
at least $\qmin^m$ and the holding probabilities at least $e^{-Qs}$.
On $\{X_s=w\}$, the displacement and the integral give $|\Xi_s|\le(1+H)s$.

\begin{prop}[Uniform large deviations]\label{prop:uniform}
For $\bP$-almost every $\omega$, every
$0\le C<\infty$, every closed $F\subseteq\RR^{d+k}$ and every open
$O\subseteq\RR^{d+k}$,
\begin{align*}
   \limsup_{t\to\infty}\ \sup_{|x|\le Ct}\frac1t\log P_x^\omega(\Xi_t/t\in F)
     &\le -\inf_F I,\\
   \liminf_{t\to\infty}\ \inf_{|x|\le Ct}\frac1t\log P_x^\omega(\Xi_t/t\in O)
     &\ge -\inf_O I,
\end{align*}
where $I$ is the rate function of Proposition~\ref{prop:origin}.
\end{prop}

\begin{proof}
Write $p_x^\omega(t,A)=P_x^\omega(\Xi_t/t\in A)$. For Borel $A$ this is
measurable in $\omega$ and equals $p_0^{T_x\omega}(t,A)$.
Indeed, at the rings of a rate-$Q$ Poisson clock use independent uniform
marks to choose each step with probability equal to its rate divided by $Q$,
and otherwise stay put. The displacement and the time integral are measurable
functions of the marks, the clock and $\omega$. The same marks and clock
give identical displacements and integrals from $x$ in $\omega$ and from
$0$ in $T_x\omega$.

Take balls $B(c,r)$ with rational centres and positive rational radii. For
each such ball and rational $a<\inf_{\bar B(c,r)}I$ or $b>\inf_{B(c,r)}I$,
respectively, form the events
\[
 G_N^U=\bigcap_{n\ge N}\{p_0^\omega(n,\bar B(c,r))\le e^{-an}\},
 \qquad
 G_N^L=\bigcap_{n\ge N}\{p_0^\omega(n,B(c,r))\ge e^{-bn}\},
\]
where $n,N$ are positive integers. For each test their probabilities
increase to one by Proposition~\ref{prop:origin}. Apply Lemma~\ref{lem:ergodic}
to the countable family of all these events and fix an environment on its
probability-one event. Suppress $\omega$ below.

The case $C=0$ follows from $C=1$. Fix $C>0$, concentric rational balls of radii $r<R$ and
$0<\delta<1$ with $2(1+H+|c|)\delta<R-r$. For either test below choose
$N$ so large that the lemma applies with $\eps=\delta/\sqrt d$.
For all large real $t$ and every $|x|\le Ct$ it supplies a site $g$ good
for that test with $|g-x|_1\le\delta t$. If a path of duration $u$ has
average in $\bar B(c,r)$, prepending a bridge of duration
$s\in[\delta t,\delta t+1]$ as in \eqref{s3:eq:bridge} gives an average
at distance at most
\[
   \frac{ur+(1+H+|c|)s}{u+s}<R
\]
from $c$ whenever $u+s\ge t$ and $t$ is large. This uses additivity of $\Xi$.

The upper bound uses a bridge from the good site $g$ to $x$, and the lower bound
uses a bridge from $x$ to $g$. For the upper bound take $g$ good for $\bar B(c,R)$
with exponent $a<\inf_{\bar B(c,R)}I$. With $n=\lceil(1+\delta)t\rceil$ and
$s=n-t$, the Markov property gives
\[
   e^{-Ds}p_x(t,\bar B(c,r))\le p_g(n,\bar B(c,R))\le e^{-an}.
\]
For the lower bound take $g$ good for $B(c,r)$ with exponent $b>\inf_{B(c,r)}I$.
With $n=\lfloor(1-\delta)t\rfloor$ and $s=t-n$, we obtain
\[
   p_x(t,B(c,R))\ge e^{-Ds}p_g(n,B(c,r))\ge e^{-Ds-bn}.
\]
Both comparison times $n$ are integers and eventually exceed $N$. Taking
logarithms and dividing by $t$ gives, as $t\to\infty$, the upper bound
$D\delta-a(1+\delta)$ and the lower bound $-D\delta-b(1-\delta)$,
uniformly in $x$. Let $\delta\downarrow0$.

For open $O$, each $z\in O$ of finite rate lies in rational balls
$z\in B(c,r)\subset B(c,R)\subset O$. Let $b\downarrow I(z)$ and then
take the supremum over $z$. For closed $F$, fix a rational $a<\inf_F I$.
The Poisson clock count $\Pi_t$ bounds the number of jumps, so
$|\Xi_t|\le\Pi_t+Ht$. Its exponential moment gives
$\sup_x p_x(t,\{|z|>M\})\le\exp\{t[Q(e-1)+H-M]\}$.
Choose $M$ so that this is at most $e^{-at}$. By lower semicontinuity,
each point of $F\cap\bar B(0,M)$ lies in a rational ball $B(c,r)$ with
$r<R$ and $\bar B(c,R)\subset\{I>a\}$. On the latter compact ball
$\inf I>a$. Take a finite subcover by the smaller balls. Summing their
upper bounds and the tail gives the upper exponent $-a$, and letting
$a\uparrow\inf_F I$ proves the claim.
\end{proof}

\section{The speed spectrum: proof of Theorem~\ref{thm:spectrum}}\label{sec:bounds}

Fix an environment in the full-measure set of Proposition~\ref{prop:uniform}.
Use Euclidean norms throughout this section.

\subsection{First moments and the upper bound}

Let $\cN_t(F)$ count the particles $u\in N_t$ with $\Sigma_t(u)\in F$.
Put $H_h=\{y:\bmin\le y_1\le\bmax,\ |y|\le\|h\|_\infty\}$ and $Q=2d\qmax$.
Write $J(a)=0$ for $0\le a\le Q$ and $J(a)=a\log(a/Q)-a+Q$ for $a>Q$.
Fix $a_0>Q$ with $J(a_0)>\bmax+1$.

\begin{prop}[Upper bounds]\label{prop:upper}
We have $I(v,y)\ge J(|v|)$ and $I(v,y)=\infty$ for $y\notin H_h$.
The function $L$ is concave and upper semicontinuous with compact superlevel sets.
It is positive somewhere, and $K$ is nonempty, compact and convex.
For every closed $F\subseteq\RR^{d+k}$,
\begin{equation}\label{s4:eq:first}
  \limsup_{t\to\infty}t^{-1}\log\EE\cN_t(F)\le\sup_F L .
\end{equation}
For each fixed $z=(v,y)$, almost surely $E(v,y)$ is empty if $L(z)<0$ and
$\dimH E(v,y)\le L(z)$ otherwise. Moreover, almost surely as $t\to\infty$,
\begin{equation}\label{s4:eq:outer}
  \max_{u\in N_t}\operatorname{dist}(\Sigma_t(u),K)\longrightarrow0 .
\end{equation}
\end{prop}

\begin{proof}
All histories lie in $H_h$, so the open-set lower bound at the origin gives $I=\infty$
off $\RR^d\times H_h$. Uniformisation dominates the number of jumps in time $t$ by a
Poisson variable of mean $Qt$ with upper-tail exponent $J$. On a ball of radius
$0<r<|v|-Q$ about $(v,y)$ the displacement requires at least $t(|v|-r)$ jumps.
The open-set lower bound and the Poisson bound give $I(v,y)\ge J(|v|-r)$.
Letting $r\downarrow0$ gives $I(v,y)\ge J(|v|)$, also true for $|v|\le Q$.
Since $I$ is good and convex, $L$ is upper semicontinuous and concave,
with compact superlevel sets ($\{L\ge c\}\subseteq\{I\le\bmax-c\}$).
The full-space upper bound and goodness give a point $(\bar v,\bar y)$ with $I(\bar v,\bar y)=0$.
By (A3), $L(\bar v,\bar y)=\bar y_1\ge\bmin>0$, so $\{L>0\}$ is nonempty
and $K=\{L\ge0\}$ is nonempty, compact and convex.

The first history coordinate is the average branching rate. Lemma~\ref{lem:m21}
therefore gives
\[
 \EE\cN_t(F)=E_0\!\left[e^{tA_{t,1}}\mathbf1_{\{\Sigma_t\in F\}}\right].
\]
Cover $[\bmin,\bmax]$ by
finitely many closed intervals $[b,b+\delta]$. On the closed slice
$F_b=F\cap\{b\le y_1\le b+\delta\}$, the upper bound at the origin gives
exponent at most $b+\delta-\inf_{F_b}I\le\sup_F L+\delta$ for this expectation
restricted to the slice. Sum and let $\delta\downarrow0$ to obtain \eqref{s4:eq:first}.
For each such $F$, almost surely every $c>\sup_F L$ admits a threshold $n_0(c)$ such that
\begin{equation}\label{s4:eq:counts}
  \cN_n(F)\le e^{nc}\qquad\text{for all integers }n\ge n_0(c).
\end{equation}
Indeed, for rational $c>c'>\sup_F L$, Markov's inequality bounds the failure probability by
$e^{-n(c-c')}$ for large $n$. Borel--Cantelli and density give the claim for every $c>\sup_F L$.
A negative $c$ gives eventual emptiness.

Take the common event in \eqref{s4:eq:counts} for $\{|v|\ge a_0\}$ and
$F_\delta=\{\operatorname{dist}(\cdot,K)\ge\delta\}$ for rational $\delta>0$.
Since $J(a_0)>\bmax$, eventually $|X_u(n)|\le a_0n$ for every $u\in N_n$.
To pass to real times let $D_n$ be the greatest number of jumps on any
ancestral segment in $[n,n+1]$. Every such segment extends to time $n+1$.
Lemma~\ref{lem:m21} at $n+1$ bounds $\PP(D_n\ge\delta n)$ by
$e^{\bmax(n+1)}\Pr\{\operatorname{Pois}(Q)\ge\delta n\}$, summable for
every $\delta>0$. Hence $D_n=o(n)$ almost surely. For $n\le t\le n+1$,
the velocity of a particle and that of its ancestor at $n$ differ by at
most $(D_n+a_0)/n$, and their histories by at most $2\|h\|_\infty/n$.
For each $\delta>0$, $\sup_{F_\delta}L<0$: otherwise compactness of $\{L\ge-1\}$
and upper semicontinuity give a limit point in $F_\delta\cap K$. Thus \eqref{s4:eq:counts}
for rational $\delta>0$ and interpolation give \eqref{s4:eq:outer}.

Fix $z=(v,y)$. For each rational $c>L(z)$, upper semicontinuity gives a closed ball $F$
about $z$ of positive radius with $\sup_F L<c$. Take \eqref{s4:eq:counts} on the common
event for these balls. Each ray in $E(v,y)$ has $\Sigma_n\in F$ from some integer $n_0$ onwards.
For $L(z)<0$ choose $c<0$, giving eventual absence. Otherwise group the rays by $n_0$.
For all sufficiently large $n\ge n_0$ each group is covered by at most $e^{nc}$ cylinders
of diameter at most $e^{-n}$, so has dimension at most $c$. Take the countable union and let $c\downarrow L(z)$.
\end{proof}

\subsection{Descendants that track a fixed target}

Fix $z=(v,y)$ with $L=L(z)>0$. We retain descendants whose ancestral paths
track $z$ on each sub-block. To estimate their second moment we count pairs
according to the sub-block in which they split (Figure~\ref{s4:fig:block}).
Increasing the block lengths and tightening the tracking constraints gives
a measure on rays with limit $z$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.87cm,y=.74cm,font=\small]
\draw[->] (0,3.1)--(13.1,3.1) node[right] {$t$};
\foreach \x/\tick in {.4/{T_{j-1}},2.4/{T_j},5.4/{T_{j+1}},9.8/{T_{j+2}}}{
  \draw (\x,2.99)--(\x,3.21) node[above] {$\tick$};}
\draw[<->] (2.4,2.8)--(5.4,2.8) node[midway,below] {$\lambda_j$};
\draw[dashed,gray] (2.4,2.96)--(.5,1.58);
\draw[dashed,gray] (5.4,2.96)--(12.5,1.58);
\fill[gray!20] (4.5,-1.75) rectangle (6.5,1.5);
\draw (.5,1.5)--(12.5,1.5);
\foreach \i in {0,...,6} {\draw (.5+2*\i,1.4)--(.5+2*\i,1.6);}
\draw[<->] (.5,1.22)--(2.5,1.22) node[midway,below] {$\sigma_j$};
\draw[thick] (.5,-.45)--(1.5,-.3)--(2.5,-.55)--(3.5,-.35)--(4.5,-.5)--(5.6,-.45);
\draw[thick] (5.6,-.45)--(6.5,-.12)--(8.5,.12)--(10.5,.35)--(12.5,.47);
\draw[thick] (5.6,-.45)--(6.5,-.83)--(8.5,-.99)--(10.5,-1.25)--(12.5,-1.4);
\foreach \x/\y in {5.6/-.45,12.5/.47,12.5/-1.4} {\fill (\x,\y) circle (2pt);}
\node at (2.65,.05) {shared prefix};
\node at (9.8,-.42) {independent suffixes};
\node[below] at (5.5,-1.75) {split sub-block};
\end{tikzpicture}
\caption{Two descendants of one particle in the block $[T_j,T_{j+1}]$ of length $\lambda_j$; sub-blocks have length $\sigma_j$.
The shared prefix and the two suffixes obey the tracking and jump constraints. In the shaded sub-block containing the
separating split, the unrestricted Yule second moment bounds the number of ordered pairs.}
\label{s4:fig:block}
\end{figure}

Put $I_z=I(z)<\bmax$ and
$\iota(\eps)=I_z-\inf_{\bar B(z,\eps)}I\downarrow0$ as $\eps\downarrow0$.
Fix $M>Q$ with $J(M)\ge\bmax+2$. A block of length $\lambda=n\sigma$
has $n$ sub-blocks of length $\sigma$. A path is retained if, on each
sub-block, its increment divided by $\sigma$ lies in $B(z,\eps)$ and it
makes at most $M\sigma$ jumps. Measure time and increments from the start of the block.
Write $N(x)$ for the number of retained descendants from $x\in\ZZ^d$ and $e(x)=\EE_x N(x)$.

\begin{lem}[One block]\label{lem:block}
Let $n\ge1$ be an integer, $\sigma\ge1$, $\lambda=n\sigma$, $0<\eps,\delta\le1$ and $R\ge0$.
For a path from $x\in\ZZ^d$ whose first $m$ sub-blocks satisfy the two retention conditions, $0\le m\le n$, the first bound below holds; on a retained path the second holds for every real $0\le r\le\lambda$,
\begin{equation}\label{s4:eq:track}
 |X_{m\sigma}|\le |x|+m\sigma(|v|+\eps),\qquad |\Xi_r-rz|\le\eps\lambda+c_1\sigma,
\end{equation}
where $c_1=M+\|h\|_\infty+|z|$. At $r=\lambda$ the error is at most $\eps\lambda$.
Suppose that every $x'\in\ZZ^d$ with $|x'|\le R$ satisfies
\begin{equation}\label{s4:eq:window}
 P_{x'}(\Xi_\sigma/\sigma\in B(z,\eps))\ge e^{-\sigma(I_z+\delta)},\qquad
 P_{x'}(\Xi_\sigma/\sigma\in\bar B(z,\eps))\le e^{-\sigma(I_z-\iota(\eps)-\delta)} .
\end{equation}
Put
\[
 a=\eps+\delta+\frac{n\log2}{\lambda},\qquad
 b=4\eps+2\iota(\eps)+4\delta+\frac{2\bmax}{n}
                       +\frac{n\log4+\log(4n)}{\lambda}.
\]
For $|x|+(|v|+\eps)\lambda\le R$,
\[
 e(x)\ge e^{\lambda(L-a)},\qquad \EE_x[N(x)^2]\le e^{\lambda b}e(x)^2.
\]
\end{lem}

\begin{proof}
The sum of the errors on $m$ completed sub-blocks has norm at most $m\sigma\eps$.
This gives the grid bound and the endpoint estimate. On an unfinished sub-block the jump cap
and bounded integrand add an error at most $c_1\sigma$.
The jump cap costs at most $e^{-\sigma J(M)}\le e^{-\sigma(I_z+2)}$ in
probability per sub-block. Subtract this from the first bound in
\eqref{s4:eq:window} to obtain at least $\tfrac12e^{-\sigma(I_z+\delta)}$.
After each success the next start lies within $R$ by \eqref{s4:eq:track}.
Iteration and Lemma~\ref{lem:m21}, using the weight at least
$e^{\lambda(y_1-\eps)}$ on a retained path, give
$e(x)\ge 2^{-n}e^{\lambda(L-\eps-\delta)}=e^{\lambda(L-a)}$.

For the upper estimates put $D=L+\eps+\iota(\eps)+\delta>0$.
On one closed-ball step the weight is at most $e^{\sigma(y_1+\eps)}$.
Thus \eqref{s4:eq:window} bounds the expected count by $e^{\sigma D}$.
Iterating with an indicator $\mathbf1_{\{|X_{m\sigma}|\le R\}}$ at each
step start gives $e^{m\sigma D}$ for $m$ constrained steps. In particular
$e(x)\le e^{\lambda D}$.

Count ordered pairs by the last grid time $k\sigma$ at which they have
a common ancestor. The expected number of possible common ancestors is at
most $e^{k\sigma D}$. For the split sub-block, many-to-two
(Lemma~\ref{lem:m21}) bounds the expected number of ordered pairs from
any one particle, without path constraints, by the Yule bound
\[
  2\int_0^\sigma\bmax\,e^{\bmax s+2\bmax(\sigma-s)}\,ds
  =2(e^{2\bmax\sigma}-e^{\bmax\sigma})\le 2e^{2\bmax\sigma}.
\]
At $(k+1)\sigma$ keep the restriction $|X|\le R$ on \emph{both} descendants, valid by
\eqref{s4:eq:track}. Conditional on that generation their independent suffixes
contribute at most $e^{2(n-k-1)\sigma D}$, also when the suffixes are empty.
The two radius restrictions can now be dropped in bounding the split count.
Summing over the possible split sub-blocks gives
\[
 \EE_x[N(x)(N(x)-1)]
 \le\sum_{k=0}^{n-1} e^{k\sigma D}\,2e^{2\bmax\sigma}\,
                         e^{2(n-k-1)\sigma D}
 \le 2n e^{2\bmax\sigma+2\lambda D}.
\]
The last bound also dominates the diagonal $e(x)$. Dividing by the squared first-moment
lower bound yields
\[
  \frac{\EE_x[N(x)^2]}{e(x)^2}
  \le 4n\,4^n e^{\lambda(4\eps+2\iota(\eps)+4\delta+2\bmax/n)}
  =e^{\lambda b}.
\]
\end{proof}

\begin{lem}[Schedule]\label{s4:lem:schedule}
Put $B_v=|v|+1$ and $C_q=B_vq(q+1)$ for integers $q\ge1$. For this $z$ and environment there are
blocks of Lemma~\ref{lem:block} with $T_0=0$, $T_{j+1}=T_j+\lambda_j$,
$n_j=q(j)$, $\sigma_j=\lambda_j/q(j)$ and $\eps_j=\delta_j=1/q(j)$.
For every $j\ge0$ the windows \eqref{s4:eq:window} hold with $R_j=C_{q(j)}\sigma_j$,
and $|x|+(|v|+\eps_j)\lambda_j\le R_j$ for $|x|\le B_vT_j$.
The errors satisfy $a_j\le L/2$, $b_j\le L/8$, and $1\le\lambda_j$, $\lambda_{j+1}\le2\lambda_j$.
As $j\to\infty$, $q(j),\lambda_j\to\infty$, $a_j,b_j\to0$, $\lambda_j=o(T_j)$ and $T_{j+1}/T_j\to1$.
With $S_{k,l}=\sum_{i=k}^{l-1}\lambda_i(L-a_i)$ for integers $0\le k\le l$ (the empty sum is zero),
\[
 S_{k,l}=LT_l+o(T_l)\quad(l\to\infty,\ k\text{ fixed}),\qquad
 \sum_{i=0}^{l}\eps_i\lambda_i+c_1\sigma_l=o(T_l).
\]
\end{lem}

\begin{proof}
At each fixed integer $q\ge1$ take $n=q$ and $\eps=\delta=1/q$.
Proposition~\ref{prop:uniform} gives $t_q=t_q(\omega,z)\ge q$ such that
\eqref{s4:eq:window} holds with $R=C_q\sigma$ for every $\sigma\ge t_q$,
using $\inf_{B(z,1/q)} I\le I_z$ for the open ball.
In the formulas for $a,b$ with $\lambda=q\sigma$, the terms independent of $\sigma$
vanish as $q\to\infty$. Choose $q_0$ large, then enlarge each $t_q$ so that
$a\le L/2$ and $b\le L/8$ for $q\ge q_0$ and $\sigma\ge t_q$.

Start at $T_0=0$ with $q(0)=q_0$ and $\lambda_0=q_0^2t_{q_0}$. Given
$T_j=T_{j-1}+\lambda_{j-1}$ for $j\ge1$, keep the previous stage $q$
unless $T_j\ge(q+1)^2t_{q+1}$, in which case advance to $q+1$.
Set $\lambda_j=T_j/q(j)$ and $\sigma_j=\lambda_j/q(j)$, the latter
definition also applying at $j=0$. For $j\ge1$ we have
$T_j\ge q(j)^2 t_{q(j)}$ by induction, so $\sigma_j\ge t_{q(j)}$ for
every block. A stage that persists multiplies $T_j$ by $1+1/q$, hence
eventually reaches the next threshold. Consequently $q(j)\to\infty$,
$\lambda_j\ge q(j)^2\to\infty$, $\lambda_j=o(T_j)$ and $T_{j+1}/T_j\to1$.
Also $\lambda_{j+1}\le2\lambda_j$, since $q(j)$ is nondecreasing and
$\lambda_1\le\lambda_0$. The ratio $B_v T_{j+1}/\sigma_j$ equals $C_{q(j)}$
for $j\ge1$ and $B_v q_0\le C_{q_0}$ for $j=0$.
Thus every start $|x|\le B_vT_j$ satisfies
$|x|+(|v|+\eps_j)\lambda_j\le B_vT_{j+1}\le C_{q(j)}\sigma_j$,
with $\eps_j=1/q(j)$. Denote the block counts, means and errors by
$N_j(x),e_j(x),a_j,b_j$. Both $a_j$ and $b_j$ tend to zero by their
formulas and $\lambda_j\ge q(j)^2$. For fixed $k$, $S_{k,l}=LT_l+o(T_l)$
since $\sum_{i<l}\lambda_i=T_l$ and the weighted average of the $a_i$ tends to zero.
For the tracking errors the total weight is $\sum_{i\le l}\lambda_i=T_{l+1}\sim T_l$,
and $\sigma_l\le\lambda_l=o(T_l)$.
\end{proof}

\subsection{The measure on retained rays}

Let $(\cF_t)$ be the natural filtration of the process from a fixed site. Fix a deterministic
time $\theta\ge0$ and integer $j_0\ge0$. A trial starts from a finite, possibly empty,
$\cF_\theta$-measurable $S\subseteq N_\theta$ with $|X_u(\theta)|\le B_vT_{j_0}$ for $u\in S$.
Its generation $k\ge j_0$ is observed at $\tau_k=\theta+T_k-T_{j_0}$.
Start with $\cG_{j_0}=S$. The children of $u\in\cG_k$ are the descendants
at $\tau_{k+1}$ retained by block $k$, and together they form $\cG_{k+1}$.
We index each particle by its generation as well as its label.
Give every $u\in S$ weight $p_u=1$ and each child of $u\in\cG_k$ weight $p_u/e_k(X_u(\tau_k))$.

\begin{lem}[Mass and probability of success]\label{s4:lem:mass}
Fix a trial with the schedule of Lemma~\ref{s4:lem:schedule}. For $k\ge j_0$ and $u\in\cG_k$,
the martingale $M_l^u=\sum_{w\in\cG_l,\,w\succeq u}p_w/p_u$, $l\ge k$, where $w\succeq u$ means that $w=u$ or $w$ is a retained descendant of $u$,
converges almost surely and in $L^2$ to $W^u$. Given $\cF_{\tau_k}$, these limits
are independent over $u\in\cG_k$, with mean one and second moment at most $1+V_k$, where
\begin{equation}\label{s4:eq:variance}
 V_k=\sum_{l\ge k}e^{\lambda_l b_l-S_{k,l}}\le e^{\lambda_k b_k}+(e^{L/4}-1)^{-1},
 \qquad \log(1+V_k)=o(T_k).
\end{equation}
Almost surely $p_uW^u=\sum_{w\text{ child of }u}p_wW^w$ at every retained individual.
With $W=\sum_{u\in S}W^u$,
\begin{equation}\label{s4:eq:success}
 \PP(W>0\mid\cF_\theta)\ge \frac{\#S}{\#S+V_{j_0}} .
\end{equation}
\end{lem}

\begin{proof}
By \eqref{s4:eq:track}, the absolute positions at $\tau_k$ are bounded by
$B_vT_{j_0}+\sum_{i=j_0}^{k-1}(|v|+\eps_i)\lambda_i\le B_vT_k$.
Thus Lemma~\ref{lem:block} gives positive means at every generation, including when $v=0$.
Conditionally on $\cF_{\tau_l}$ the retained individuals reproduce independently, and each normalised
offspring count has mean one. Hence $M_l^u$ is a martingale starting at one. Along a retained line the product of the
inverse means gives
\[
 \frac{p_w}{p_u}\le\prod_{i=k}^{l-1}e^{-\lambda_i(L-a_i)}=e^{-S_{k,l}}
 \qquad(w\in\cG_l,\ w\succeq u).
\]
The conditional variance of each normalised offspring count is at most
$e^{\lambda_l b_l}$ by Lemma~\ref{lem:block}. Consequently
\[
 \EE[(M_{l+1}^u-M_l^u)^2\mid\cF_{\tau_l}]
 \le e^{\lambda_l b_l}\sum_{w\succeq u,\ w\in\cG_l}
        \left(\frac{p_w}{p_u}\right)^2
 \le e^{\lambda_l b_l-S_{k,l}}M_l^u .
\]
Taking expectations given $\cF_{\tau_k}$ and summing the orthogonal
increments bounds the variance by the sum $V_k$ in \eqref{s4:eq:variance}.
For $l>k$, $\lambda_lb_l\le L\lambda_{l-1}/4$ and
$S_{k,l}\ge(L/2)\sum_{i=k}^{l-1}\lambda_i$, so the exponent is at most
$-(l-k)L/4$. Summing gives \eqref{s4:eq:variance}, since $\lambda_k=o(T_k)$ and $b_k$ is bounded.

The $L^2$ bound gives the asserted convergence and conditional moments. Take the common
event of convergence for the countably many individuals in this trial. Independence of subtrees
given $\cF_{\tau_k}$ gives conditional independence within generation $k$. Passing to the limit
in the finite sum over children gives additivity. If $S=\emptyset$, both sides of
\eqref{s4:eq:success} vanish. Otherwise $W$ has conditional mean $\#S$ and variance at most
$\#S\,V_{j_0}$ given $\cF_\theta$, so conditional Cauchy--Schwarz gives \eqref{s4:eq:success}.
\end{proof}

\begin{prop}[Dimension of retained rays]\label{s4:prop:retained}
Fix a trial as in Lemma~\ref{s4:lem:mass}. The set
$D_S=\{\gamma\in\dT:\gamma_{\tau_k}\in\cG_k\text{ for all }k\ge j_0\}$
is compact and every ray in it satisfies $\Sigma_t(\gamma)\to z$ through real times.
Almost surely the cylinder masses $p_uW^u$ define a finite Borel measure $\mu$ on $D_S$
of mass $W$, with
\[
 \liminf_{r\downarrow0}\frac{\log\mu(\bar B(\gamma,r))}{\log r}\ge L
 \qquad\text{for }\mu\text{-almost every }\gamma .
\]
Almost surely on $\{W>0\}$, $D_S\ne\emptyset$ and $\dimH E(v,y)\ge\dimH D_S\ge L$.
\end{prop}

\begin{proof}
The set $D_S$ is an intersection of finite unions of closed cylinders in the compact boundary. By finite branching,
a retained cylinder without infinite continuation has no descendants at some generation,
so its mass is zero. On $D_S$ the generation cylinders form refining clopen partitions
with diameters tending to zero, so they generate the Borel sets. The consistent masses
$p_uW^u$ are finitely additive on their algebra. By compactness any clopen cover of an
algebra set has a finite subcover, so the masses give a premeasure and extend to a Borel measure of mass $W$.

Let $\gamma\in D_S$ and $t\in[\tau_k,\tau_{k+1}]$. Additivity, the endpoint
error on each completed block and \eqref{s4:eq:track} on the unfinished
block give
\[
 |\Xi_t(\gamma)-tz|\le |\Xi_\theta(\gamma)-\theta z|
          +\sum_{i=j_0}^{k}\eps_i\lambda_i+c_1\sigma_k .
\]
The prefix is finite, the sum is $o(T_k)$ and $\sigma_k\le\lambda_k=o(T_k)$.
The two endpoints satisfy $\tau_k/T_k\to1$ and $\tau_{k+1}/T_k\to1$.
Dividing by $t$ proves $\Sigma_t(\gamma)\to z$ through all real times,
so $D_S\subseteq E(v,y)$.

For rational $\eta>0$ let $F_k^\eta$ be the union of retained cylinders
at $\tau_k$ with $W^u>e^{\eta T_k}$. Condition first on $\cF_{\tau_k}$ for the second moments,
then on $\cF_\theta$ for the mean of $\sum_{u\in\cG_k}p_u$. This gives
\[
 \EE[\mu(F_k^\eta)\mid\cF_\theta]
 \le e^{-\eta T_k}\EE\!\left[\sum_{u\in\cG_k}p_u(W^u)^2
                       \,\middle|\,\cF_\theta\right]
 \le e^{-\eta T_k}(1+V_k)\#S .
\]
This is summable in $k$ by \eqref{s4:eq:variance} and $T_k\ge k$. Conditional Tonelli gives
$\sum_k\mu(F_k^\eta)<\infty$ almost surely, hence $\mu(\limsup_k F_k^\eta)=0$.
Intersecting over rational $\eta>0$, almost surely $\mu$-almost every ray belongs to
only finitely many $F_k^\eta$ for each such $\eta$. For such a ray and
$e^{-\tau_{k+1}}\le r<e^{-\tau_k}$, the closed ball of radius $r$ is
contained in the cylinder through $u=\gamma_{\tau_k}$. For all large $k$,
\[
   \mu(\bar B(\gamma,r))\le p_uW^u
        \le \exp(\eta T_k-S_{j_0,k})=\exp[-T_k(L-\eta-o(1))].
\]
For rational $0<\eta<L$, $-\log r\le\tau_{k+1}\sim T_k$ gives lower local dimension
at least $L-\eta$. Let $\eta\downarrow0$. On $\{W>0\}$ the set $D_S$ has positive mass,
so Lemma~\ref{lem:mdp} gives $\dimH E(v,y)\ge\dimH D_S\ge L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spectrum}]
Proposition~\ref{prop:upper} gives emptiness for $L(z)<0$ and the dimension upper bound for $L(z)>0$.
Fix $z$ with $L(z)>0$. Run the process from the origin without constraints up to
$s_j=B_vT_j/(1+a_0)$. Since $a_0s_j\le B_vT_j$, many-to-one and the Poisson bound give
$\PP(\max_{u\in N_{s_j}}|X_u(s_j)|>B_vT_j)\le e^{s_j(\bmax-J(a_0))}$.
By (A3) the population dominates a rate-$\bmin$ Yule process. Its geometric law gives
$\PP(\#N_{s_j}<e^{\bmin s_j/2})\le e^{-\bmin s_j/2}$.
At time $s_j$ start block $j$ with $S=N_{s_j}$ if all particles lie in $|x|\le B_vT_j$
and $\#N_{s_j}\ge e^{\bmin s_j/2}$, and with $S=\emptyset$ otherwise.
For the mass $W_j$ of this trial, \eqref{s4:eq:success} gives
\[
 \PP(W_j=0)\le e^{s_j(\bmax-J(a_0))}+(1+V_j)e^{-\bmin s_j/2}\longrightarrow0
\]
by \eqref{s4:eq:variance}. Thus $\PP(\bigcap_{j\ge1}\{W_j=0\})\le\inf_{j\ge1}\PP(W_j=0)=0$.
Apply Proposition~\ref{s4:prop:retained} on the common event for these countably many trials.
Almost surely at least one trial has positive mass, so $E(v,y)$ is nonempty and its dimension is $L(z)$ by the upper bound.
\end{proof}

\section{The shape and the history of the leaders}\label{sec:leaders}

\begin{proof}[Proof of Corollary~\ref{cor:shape}]
Put $D_t=\{\Sigma_t(u):u\in N_t\}$. By Proposition~\ref{prop:upper}, $K$ is
compact and convex, and almost surely $\sup_{z\in D_t}\operatorname{dist}(z,K)\to0$.
Fix $z_0$ with $L(z_0)>0$. For $z\in K$ and $0<s\le1$, concavity gives
$L((1-s)z+sz_0)\ge sL(z_0)>0$. Thus $\{L>0\}$ contains a countable
set dense in $K$. By Theorem~\ref{thm:spectrum}, almost surely every point
of this set is realised by a ray. For any $r>0$ choose a finite $r$-net of
$K$ from the set. Eventually the statistics on these finitely many rays lie
within $r$ of their limits, so $\sup_{z\in K}\operatorname{dist}(z,D_t)\le2r$.
This proves Hausdorff convergence to $K$. Projection onto velocities is
$1$-Lipschitz, and the directional maxima differ by at most $|\theta|$ times
the Hausdorff distance, for every $\theta$.
\end{proof}

Fix $\theta\in\RR^d\setminus\{0\}$, write $z=(v,y)$ and let
$F_\theta=\{(v,y)\in K:\theta\cdot v=m_\theta\}$ be the contact face.

\begin{prop}[Particles near the front]\label{prop:window}
For every $\eta>0$ there is a $\delta>0$ such that for almost every environment,
almost surely, for all sufficiently large $t$, every $u\in N_t$ with
$\theta\cdot X_u(t)\ge(m_\theta-\delta)t$ satisfies
$\operatorname{dist}(\Sigma_t(u),F_\theta)<\eta$.
\end{prop}

\begin{proof}
If the conditions $\operatorname{dist}(z,K)\le\delta$ and
$\theta\cdot v\ge m_\theta-\delta$ did not imply $\operatorname{dist}(z,F_\theta)<\eta$
for any $\delta>0$, counterexamples with $\delta=1/n$ would have a limit
point in $K$ with $\theta\cdot v=m_\theta$, hence in $F_\theta$.
Proposition~\ref{prop:upper} gives the first condition eventually for every particle.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:leaders}]
By Corollary~\ref{cor:shape} every choice of maximisers $u_t$ lies in the
window eventually. Apply Proposition~\ref{prop:window} with
$\eta=1/n$, $n\ge1$, and $F_\theta=\{(v_\theta,y_\theta)\}$.
\end{proof}

\section{Random branching rates on \texorpdfstring{$\mathbb Z$}{the integer lattice}}\label{sec:example}

The Bernoulli scenery satisfies (A1)--(A4) with $\qmin=\qmax=q$, $\bmin=b_->0$, $\bmax=b_+$ and $h=\beta$.
Write $\Delta=b_+-b_-$, $\bar b=\bE\beta_0=b_-+p\Delta$, $B_t=\int_0^t\beta_{X_r}\,dr$
and $d_i(s)=m(s)-s\beta_i$.

\subsection{The cost of crossing one site}

\begin{lem}[Cost per site]\label{s6:lem:cost}
For every scenery, the recursion \eqref{eq:R} has a unique $[0,1]$-valued solution.
The cost $A$ in \eqref{eq:A} is continuous, strictly increasing and strictly concave in $a$ for fixed $s$, with
\begin{equation}\label{s6:eq:bounds}
 \bE\log\bigl(1+(a+d_0(s))/q\bigr)\le A(a,s)\le\log\bigl(2+(a+|s|\Delta)/q\bigr).
\end{equation}
On $a,s\ge0$ it is jointly concave, strictly so along segments with different $s$-coordinates.
For $s>0$ its first partial derivatives are continuous up to $a=0$ (from the right in $a$),
with $0<A_a(0,s)<\infty$, $A_s(a,s)>0$ and $A_a(a,s)\to0$ as $a\to\infty$.
\end{lem}

\begin{proof}
Put $c_i=a+d_i(s)$ and denote the map in \eqref{eq:R} by $f_i$.
For the walk started at $i$, write $H_j$ for the hitting time of $j$.
The crossing transform $E_i\exp(-\int_0^{H_{i+1}}c_{X_r}\,dr)$ lies in $(0,1]$ by recurrence.
Conditioning on the first jump and restarting at $i$ after a jump to the left
gives \eqref{eq:R} for these transforms. Each $f_i$ preserves $[0,1]$.
For $0\le x\le y\le1$, putting $C=2+c_i/q$ and $\delta=y-x$ gives
\[
 f_i(y)-f_i(x)=\frac{\delta}{(C-y)(C-x)}\le\frac{\delta}{1+\delta}.
\]
After $n$ iterations the image of $[0,1]$ has width at most $1/(n+1)$ and contains
the corresponding entry of every solution. Thus the crossing transforms give the unique
solution, with $R_i=R_0\circ T_i$. Iteration from zero gives continuity in $(a,s)$
by uniform convergence. Inserting $0\le R_{-1}\le1$ in \eqref{eq:R} gives
\eqref{s6:eq:bounds}, hence continuity of $A$ by dominated convergence.
In particular $A(0,s)>0$ for $s\ne0$, $A(0,0)=0$ and $A(a,s)\to\infty$ as $a\to\infty$.

Increasing $a$ strictly decreases the crossing transform since $H_1>0$.
H\"older's inequality gives concavity in $a$, and joint concavity for $s\ge0$,
where $d_i(s)=sD_i$ with $D_i=b_+-\beta_i$. Equality would require the difference
of the integrated killing rates to be constant along almost every crossing in almost every scenery.
On a first jump to the right this difference is $(a-a'+(s-s')D_0)H_1$ for $s,s'\ge0$.
The holding time has a density and $D_0$ takes both values with positive probability.
This gives strictness when $s\ne s'$. For fixed $s$ of either sign the difference is $(a-a')H_1$.

Differentiate the finite iterates from zero. In the limit the contribution of site $-\ell$
to $q\nabla A$ is
\[
 \bE\!\left[(1,D_{-\ell})R_0\prod_{j=1}^{\ell}R_{-j}^2\right],\qquad \ell\ge0.
\]
Indeed each derivative of an input to $f_i$ contributes $R_i^2$, and the logarithm divides by $R_0$.
The same formula with finite iterates holds before passing to the limit. For $s\ge s_0>0$
each iterate at $i$ is at most $(1+s_0D_i/q)^{-1}$. Independence bounds each term in mean
by $C'\gamma^\ell$, where $\gamma=\bE(1+s_0D_0/q)^{-2}<1$. The width estimate gives
uniform convergence of each fixed term on compact rectangles, and the geometric bound
controls the tails even at $a=0$. The first term gives positivity of both derivatives.
Concavity and \eqref{s6:eq:bounds} give $A_a(a,s)\to0$.
\end{proof}

\subsection{The joint rate and the velocity exponent}

\begin{prop}\label{prop:rate}
Reflection preserves the law of the scenery, so $I(v,y)=I(-v,y)$. For $u=|v|$ write $\lambda_s(u)=\max_y\{sy-I(v,y)\}$, and recall $v_c=1/A_a(0,1)$. Then
\begin{equation}\label{s6:eq:rate}
 I(v,y)=\sup_{s\in\RR,\ a\ge0}\{sy-m(s)-a+uA(a,s)\}.
\end{equation}
At velocity zero, $I(0,y)=0$ throughout $[b_-,b_+]$. The velocity exponent
$\lambda_1(u)$ equals $b_+-uA(0,1)$ on $[0,v_c]$ and is strictly concave on $[v_c,\infty)$.
If $a_u$ minimises $a-uA(a,1)$ over $a\ge0$, the unique maximiser of $L(v,\cdot)$ is
\begin{equation}\label{s6:eq:history}
 y^*(v)=b_+-uA_s(a_u,1),\qquad \bar b<y^*(v)<b_+\quad(v\ne0).
\end{equation}
\end{prop}

\begin{proof}
Put $Z_t(\xi,s)=E_0\exp(\xi X_t+sB_t)$. The Poisson$(2qt)$ jump count gives
$t^{-1}\log E_0 e^{\gamma(\xi X_t+sB_t)}\le\gamma m(s)+2q(e^{\gamma|\xi|}-1)$ for $\gamma>1$.
Proposition~\ref{prop:origin} and Varadhan's lemma \cite[Theorem~4.3.1]{dembo_large_1998}
give $t^{-1}\log Z_t(\xi,s)\to\Lambda(\xi,s)$ for almost every scenery, where $\Lambda(\xi,s)=I^*(\xi,s)=\sup_{v,y}\{\xi v+sy-I(v,y)\}$.
Thus $\Lambda(\xi,s)$ is the abscissa of convergence of the time Laplace transform of $Z_t$.
At $m(s)+a$ with $a>0$, put $c_i=a+m(s)-s\beta_i$. By Tonelli's theorem the transform is
\[
 \sum_{j\in\ZZ}e^{\xi j}G_a(0,j),\qquad
 G_a(i,j)=E_i\int_0^\infty e^{-\int_0^t c_{X_r}\,dr}\mathbf1_{\{X_t=j\}}\,dt .
\]
For $j>0$, successive crossings give $G_a(0,j)=R_0\cdots R_{j-1}G_a(j,j)$.
The initial holding time and $c_i\ge a$ give
$(2q+a+|s|\Delta)^{-1}\le G_a(j,j)\le a^{-1}$.
Birkhoff's theorem for $\log R_i$, applied also to the reflected scenery, yields
$|j|^{-1}\log G_a(0,j)\to-A(a,s)$ as $|j|\to\infty$ for every rational $a>0$ at fixed $s$.
The series converges for $|\xi|<A(a,s)$ and diverges for $|\xi|>A(a,s)$.

For the lower bound $\Lambda(\xi,s)\ge m(s)$, independence on disjoint blocks gives,
almost surely, an interval $J$ of each length $n$ with $s\beta_i=m(s)$ throughout.
Require $X_1=z\in J$ and keep the walk in $J$ until time $t$. Its positive Dirichlet
eigenfunction, normalised to have maximum one, bounds the survival probability from below
by its value at $z$ times $e^{-\lambda_n(t-1)}$, with $\lambda_n=2q(1-\cos(\pi/(n+1)))$.
The first unit of time and the endpoint tilt cost only a constant for fixed $J$.
Thus $\Lambda(\xi,s)\ge m(s)-\lambda_n$ for every $n$. Let $n\to\infty$.
By continuity and strict increase of $A$ in $a$, the tests at rational $a>0$ now give
\begin{equation}\label{s6:eq:pressure}
 \Lambda(\xi,s)=
 \begin{cases}
 m(s),& |\xi|\le A(0,s),\\
 m(s)+a,& |\xi|=A(a,s),\quad a>0.
 \end{cases}
\end{equation}
In the spatial conjugate, choose $\xi$ with the sign of $v$. The endpoint of the flat
interval corresponds to $a=0$ and the outer branch to $a>0$. Conjugating also in $s$
gives \eqref{s6:eq:rate} since $I=I^{**}$. Partial conjugation gives
\begin{equation}\label{s6:eq:partial}
 \lambda_s(u)=m(s)+\min_{a\ge0}\{a-uA(a,s)\}.
\end{equation}
Indeed $v\mapsto\inf_y(I(v,y)-sy)$ is proper, convex and lower semicontinuous
since histories lie in the compact interval $[b_-,b_+]$. Its conjugate is $\Lambda(\cdot,s)$.
The logarithmic bound \eqref{s6:eq:bounds} ensures attainment in $a$.

At $v=0$, $I(0,y)=\sup_s(sy-m(s))$ vanishes on $[b_-,b_+]$ and is infinite outside.
Thus $L(0,y)=y$ on this interval and $y^*(0)=b_+$.
For $u>0$ the endpoint histories have infinite cost. For instance, $a=0$ and $s>0$
give $I(v,b_+)\ge u(1-p)\log(1+s\Delta/q)\to\infty$. For $b_-$ use $s\to-\infty$.

At $s=1$ the derivative of $a-uA(a,1)$ is $1-uA_a(a,1)$. Hence the minimiser $a_u$
is zero for $u\le v_c$. For $u>v_c$ it solves $A_a(a_u,1)=1/u$ and increases
strictly and continuously. Comparing \eqref{s6:eq:partial} at the minimisers for $u$
and $u+h$ gives $\lambda_1'(u)=-A(a_u,1)$. This proves the linear branch and strict
concavity beyond it. In particular $\lambda_1$ decreases from $b_+$ and has unique zero
$v_*=\min_{a\ge0}(b_++a)/A(a,1)$ by \eqref{s6:eq:partial}. The ratio tends to infinity
by \eqref{s6:eq:bounds}.

For fixed $u$, the minimisers in \eqref{s6:eq:partial} for $s$ near $1$ stay in a common
compact interval by \eqref{s6:eq:bounds} and converge to $a_u$ by uniqueness.
Comparing the values at the two minimisers and using continuity of $A_s$ gives
$\partial_s\lambda_s(u)|_{s=1}=b_+-uA_s(a_u,1)$, including at $u=v_c$.
Every maximiser of $L(v,\cdot)$ is a supporting slope of $s\mapsto\lambda_s(u)$ at $1$,
so this derivative is the unique maximising history.

Fix $u>0$. Positivity of $A_s$ gives $y^*(v)<b_+$. Moreover $s\mapsto\lambda_s(u)$
is strictly convex on $[0,1]$. Indeed, interpolating minimisers at two distinct
values of $s$ gives a trial value in \eqref{s6:eq:partial} strictly below the chord
by joint concavity and the strictness in Lemma~\ref{s6:lem:cost}.
To find a supporting slope at zero, tilt the walk to rates $qe^{\pm\xi}$ with $2q\sinh\xi=v$.
Under its law $\widetilde P$, $X_t/t\to v$ almost surely. Independence of walk and scenery gives
\[
 \bE\widetilde E[(B_t/t-\bar b)^2]
 =\frac{2\operatorname{Var}(\beta_0)}{t^2}\int_0^t(t-r)\widetilde P(X_r=0)\,dr\to0,
\]
since the scenery covariance vanishes at distinct sites and $v\ne0$.
Along a deterministic subsequence these moments are summable. Thus for almost every scenery,
$(X_t/t,B_t/t)$ lies in the closed ball $C_\eps$ about $(v,\bar b)$ of any radius $\eps>0$
with tilted probability tending to one along this subsequence.
The density of the tilt is $\exp(\xi X_t-t\Lambda(\xi,0))$, with $\Lambda(\xi,0)=2q(\cosh\xi-1)$.
Changing back and applying the large deviation upper bound on the ball gives
$\inf_{C_\eps} I\le \xi v-\Lambda(\xi,0)+|\xi|\eps$. Letting $\eps\downarrow0$ yields
$I(v,\bar b)\le\xi v-\Lambda(\xi,0)\le\inf_y I(v,y)$ by conjugacy.
Thus $\bar b$ supports $s\mapsto\lambda_s(u)$ at zero, and strict convexity gives
$\bar b<\lambda_1(u)-\lambda_0(u)\le y^*(v)$.
For the untilted walk the same covariance identity gives $B_t/t\to\bar b$ in annealed $L^2$, since $P_0(X_r=0)\to0$
for the continuous-time symmetric walk. Together with $X_t/t\to0$, this identifies the typical-walker point in Figure~\ref{fig:spectrum}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:example}]
By Proposition~\ref{prop:rate}, the projection of $K$ is $[-v_*,v_*]$. Corollary~\ref{cor:shape} gives (a).
At either front the maximum of $L(\pm v_*,\cdot)$ is zero. By \eqref{s6:eq:partial}, $a_*=a_{v_*}$.
The unique maximising history is $y_*=b_+-v_*A_s(a_*,1)$ by \eqref{s6:eq:history}.
Corollary~\ref{cor:leaders} gives this history for both extremes. Their limiting fertile fraction is
$(y_*-b_-)/\Delta$. Since $v_*>0$, \eqref{s6:eq:history} gives $y_*>\bar b=b_-+p\Delta$, proving (b).

For (c), $\lambda_1$ decreases through zero at $v_*$, so $v_*\le v_c$ exactly when
$\lambda_1(v_c)=b_+-v_cA(0,1)\le0$, or $b_+A_a(0,1)\le A(0,1)$.
In this case $v_*=b_+/A(0,1)$. On $[0,v_c]$, \eqref{s6:eq:history} gives
$y^*(u)=b_+-uA_s(0,1)$. Thus $(y^*(u)-b_-)/\Delta$ interpolates linearly between
$1$ at zero and $\varphi_c=1-A_s(0,1)/(\Delta A_a(0,1))$ at $v_c$.
Evaluating at $v_*$ gives the stated mixture.
\end{proof}

\subsection{The leaders across parameters}

By \eqref{s6:eq:partial}, the growth lost at speed $u$ is $b_+-\lambda_1(u)=\max_{a\ge0}\{uA(a,1)-a\}$.
For $u>0$ the loss per unit distance is at least $A(0,1)$, with equality exactly when $u\le v_c$.
When $b_+A_a(0,1)<A(0,1)$, the gain $b_+$ is used up at $v_*=b_+/A(0,1)<v_c$.
Travelling at $v_c$ therefore covers the distance $v_*$ in a fraction $v_*/v_c$ of the unit time.

\subsection{Optimal ancestral paths}

\begin{proof}[Proof of Proposition~\ref{prop:paths}]
Put $\ell(u)=\max_y L(u,y)=\lambda_1(|u|)$. By \eqref{s6:eq:partial} and Proposition~\ref{prop:rate},
$\ell$ is even and concave, with $\ell(v_*)=0$. Jensen's inequality gives
\[
 B(1)\le\int_0^1\ell(\dot x(r))\,dr\le\ell\Bigl(\int_0^1\dot x(r)\,dr\Bigr)=0 .
\]
The straight path with history $y_*=y^*(v_*)$ has $B(r)=0$ throughout.
Equality in the first inequality requires $y=y^*(\dot x)$ almost everywhere by \eqref{s6:eq:history},
including $y^*(0)=b_+$ since $L(0,y)=y$. Equality in the second requires $\dot x$ to lie
almost everywhere where $\ell$ meets its supporting line at $v_*$.

For $v_*>v_c$, take the line $T(u)=b_++a_{v_*}-uA(a_{v_*},1)$ from \eqref{s6:eq:partial}.
A second contact at $u\ge0$ would make $\ell$ affine between $u$ and $v_*$, contrary to strict
concavity on $[v_c,\infty)$. For $u<0$, $\ell(u)=\ell(|u|)\le T(|u|)<T(u)$.
For $v_*\le v_c$, the line $b_+-uA(0,1)$ meets $\ell$ exactly on $[0,v_c]$ by the linear
branch, strict concavity beyond $v_c$ and evenness. At $v_*=v_c$, the bound $\dot x\le v_c$
and the mean speed $v_c$ force $\dot x=v_c$ almost everywhere. Thus in both cases of (a)
$x(r)=v_*r$ for every $r$ and $y=y_*$ almost everywhere.

If $v_*<v_c$, equality requires $0\le\dot x\le v_c$ and $y=b_+-A_s(0,1)\dot x$ almost everywhere.
This history lies between $y^*(v_c)>b_-$ and $y^*(0)=b_+$ by \eqref{s6:eq:history}.
At this history Proposition~\ref{prop:rate} gives $L(\dot x,y)=\lambda_1(\dot x)=b_+-A(0,1)\dot x$ almost everywhere.
Integrating and using $v_*=b_+/A(0,1)$ from Theorem~\ref{thm:example}(c) gives $B(r)=A(0,1)(v_*r-x(r))$.
Hence $B(r)\ge0$ exactly when $x(r)\le v_*r$, and $x(1)=v_*$ gives $B(1)=0$, proving the converse.
\end{proof}

In Figure~\ref{fig:spectrum} the open circles mark $|v|=v_c\approx1.5683$ on the ridge $y^*(v)$, and the dots mark
the endpoints of the displayed ridge, $(\pm2.0552,1.9877)$. The square is the typical walker at $(0,1.5)$ and the triangle the maximum at $(0,3)$.
Along the dashed segment $L(0,y)=y$. The contours are spaced by $1/2$ in height.

Figure~\ref{fig:leaders}(a) is not used in any proof. With $t=50$, let $x_t$ be the rightmost site at which the expected
number of particles at time $t$ is at least one. The paths are independent samples of the walk from $0$ to $x_t$ weighted by
$e^{B_t}$; by the many-to-one formula this is the ancestral law of a uniformly chosen particle at $x_t$ in the tree biased by its population there.

\printbibliography
\end{document}